\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\ii}{\mathrm i}
\newcommand{\Q}{\mathbb Q}

\newcommand{\R}{\mathbb R}

\title[Mixed Goldbach series]{Natural boundaries for mixed Goldbach series with two contributing zero pairs}
\author{Louis P. Slothouber}
\thanks{Email \href{mailto:lpslot@me.com}{lpslot@me.com}. ORCID \url{https://orcid.org/0009-0005-4535-3306}.}
\subjclass[2020]{11M26, 11M32, 11P32, 30B40}
\keywords{Goldbach Dirichlet series, arithmetic progressions, natural boundary, Dirichlet zeros}

\begin{document}
\begin{abstract}
Fix a modulus \(q\ge2\) and a reduced residue class \(b\). Assume GRH for the primitive functions inducing the characters modulo \(q\). The Goldbach Dirichlet series with slots in classes \(1,b\) has natural boundary \(\Rea s=1\) if every nonempty open interval contains a nonempty open subinterval where each nonzero frequency has at most two contributing unordered pairs of distinct zero ordinates. A pair contributes when its sum of character weights over the two orderings is nonzero. The local two-pair condition is an additional hypothesis, including for classes \(1,2\) modulo \(5\). At a fixed nonzero frequency, Gamma phase estimates and cyclotomic norms rule out cancellation of two contributions at sufficiently high ordinates. The zeta gap bound and a Landau formula at a prime in class \(b\) give contributing pairs with sum in every interval. Lean proves the continuation and boundary from the stated hypotheses, two local logarithmic derivative estimates, a zeta gap estimate, and the prime-twisted Landau limit summed over characters.
\end{abstract}
\maketitle

\section{Introduction}
For a fixed integer \(q\ge2\) and reduced classes \(a,b\) modulo \(q\), set
\[
 \Phi_{a,b;q}(s)=
 \sum_{\substack{m,n\ge1\\ m\equiv a\ (q),\ n\equiv b\ (q)}}
 \frac{\Lambda(m)\Lambda(n)}{(m+n)^s},\qquad \Rea s>2.
\]
Grouping the terms with \(m+n=k\) gives a weighted Goldbach count as the coefficient of \(k^{-s}\). Prime powers contribute in both slots. By fixed-modulus GRH we mean that every nontrivial zero of every primitive \(L\)-function inducing a character modulo \(q\) lies on the critical line. The principal character is induced by the conductor-one zeta function.

Under this hypothesis \(\Phi_{a,b;q}\) continues meromorphically to \(\Rea s>1\) by \cite[Theorem~2]{Ruppel} and \cite[Proposition~3]{BHMS}. The zero-pair sum in Section~\ref{heat} has candidate singularities at \(1+\ii(t+t')\), where \(t,t'\) run over the ordinates of the inducing functions. The other candidate poles on the line come from the meromorphic correction in Section~\ref{heat}. For each ordinate \(t\) write
\[
 P_c(t)=\sum_{\chi\bmod q}\overline{\chi(c)}\,m_\chi(t),
 \qquad m_\chi(t)=\operatorname{ord}_{1/2+\ii t}L(\,\cdot\,,\chi^*).
\]
Here \(\chi^*\) induces \(\chi\), and a function nonzero at that point contributes zero. Multiplicities from shared zeros enter the same \(P_c(t)\). Let \(\mathcal I=\{t\in\R:P_1(t)>0\}\) be the set of distinct ordinates where some multiplicity is positive. The first slot is class \(1\) because \(P_1(t)\) is the total multiplicity at \(t\). Its positivity makes the ratio \(P_b(t)/P_1(t)\) defined throughout \(\mathcal I\). A weight \(P_a(t)\) for a general first slot can vanish there. In the two slots \(1,b\), the coefficient of an unordered pair with distinct entries is
\[
 d(t,t')=P_1(t)P_b(t')+P_1(t')P_b(t),\qquad t<t',\quad t,t'\in\mathcal I.
\]
These coefficients also appear in \cite[Section~3.4]{ClassOne}. An unordered pair contributes if its pair coefficient is nonzero. A diagonal entry, when present, has coefficient \(P_1(t)P_b(t)\) counted once.

\begin{theorem}\label{main}
Assume fixed-modulus GRH. Let \(b\) be reduced modulo \(q\). Suppose every nonempty open interval contains a nonempty open subinterval in which every \(\tau\ne0\) has at most two representations \(\tau=t+t'\) by contributing unordered pairs \(\{t,t'\}\subset\mathcal I\) with \(t\ne t'\). Then \(\Rea s=1\) is a natural boundary for the meromorphic continuation of \(\Phi_{1,b;q}\).
\end{theorem}

The proof is in Section~\ref{density}. It uses the boundary criterion in Section~\ref{heat} and the two-pair noncancellation estimate in Section~\ref{two}.

The local two-pair condition says that the set of nonzero frequencies with three or more contributing distinct-ordinate pairs is nowhere dense. It concerns exact coincidences and allows arbitrarily close distinct frequencies. The condition is an assumption on the actual ordinates, including for \(1,2\) modulo \(5\). By a natural boundary we mean that no disc centered at a point of the line admits a meromorphic function agreeing with the continuation on its intersection with \(\Rea s>1\).

For comparison, linear independence of the distinct positive ordinates together with the absence of a zero ordinate implies uniqueness of every nonzero unordered sum. The local two-pair condition permits exact coincidences. For example, in the finite symmetric set \(\{\pm1,\pm2,\pm4\}\), the frequency \(3\) has the two representations \(4-1\) and \(2+1\), and every nonzero frequency has at most two representations, including diagonals. The argument below compares the magnitudes and phases of two contributions. Three complex numbers can sum to zero with unequal magnitudes and without collinearity, so that comparison alone cannot exclude cancellation among three contributions.

For the unrestricted series, Egami and Matsumoto used quantitative separation of nonzero sums of zeta ordinates \cite{EgamiMatsumoto}. Bhowmik and Schlage-Puchta obtained the boundary under RH and uniqueness of these sums \cite{BSP}. R\"uppel \cite[Theorem 3]{Ruppel} studies the boundary for arbitrary reduced classes under a quantitative separation hypothesis implying uniqueness of nonzero unordered representations. We weaken the separation condition for slots \(1,b\), with fixed-modulus GRH as defined above.

R\"uppel's residue calculation \cite[p.~146, (13)]{Ruppel} displays the symmetrized character factor for an isolated pair. As in \cite[remark after Theorem~3.6]{ClassOne}, suppose that at \(q=5\) only the principal character contributes at one ordinate and only the quadratic character at the other. In the slots \(1,2\) the two orderings then carry the factor \(1-1=0\), apart from the common multiplicities. Even when a sum has a unique representation, this calculation explains why we must find pairs whose coefficients survive symmetrization.

For class \(1\) in both slots, the author's preprint \cite{ClassOne} uses positivity of the multiplicity weights and phase control at high ordinates to handle sums with any number of pairs. The phase-cone criterion \cite[Theorem~3.1]{PhaseCones} also treats complex coefficients under sector and size bounds on the coefficients. Here we use the cyclotomic character coefficients to rule out cancellation between two terms without imposing a sector condition on those coefficients.

In Section~\ref{heat}, multiplying the corrected Mellin expression by the distance to the boundary and passing to the limit isolates the combined coefficient at a given frequency. A nonzero combined coefficient forces a pole in any meromorphic extension across that point. To prove density, suppose the combined coefficients vanish on an interval. The local two-pair condition and the high-ordinate estimate in Section~\ref{two} then force every pair coefficient to vanish on a smaller interval after excluding finitely many low-ordinate sums. In Section~\ref{density}, the same zeta ordinate in two overlapping windows links neighboring ratios \(P_b/P_1\). Vanishing of all those pair coefficients makes the ratios constant and purely imaginary at high ordinates. The Landau formula at a prime in class \(b\) contradicts that conclusion.

\section{Exponential sums and boundary coefficients}\label{heat}
We use the product of two exponential sums to obtain the simple-pole terms. Cantarini, Gambini and Zaccagnini \cite[(8)--(9) and Lemma~1]{CGZ} use these residue-class sums and Gamma-weighted zeros for Ces\`aro averages.
Let \(h=\varphi(q)\), \(\alpha=1/h\), \(z_t=1/2+\ii t\), and
\[
 F_c(x)=\sum_{n\equiv c\ (q)}\Lambda(n)e^{-nx},\qquad
 D_c(z)=\sum_{n\equiv c\ (q)}\Lambda(n)n^{-z}\quad(\Rea z>1).
\]
Character orthogonality gives
\[
 D_c(z)=\frac1h\sum_{\chi\bmod q}\overline{\chi(c)}
 \left(-\frac{L'}{L}(z,\chi^*)-
 \sum_{\substack{p\mid q\\p\nmid f_\chi}}
 \frac{\chi^*(p)p^{-z}\log p}{1-\chi^*(p)p^{-z}}\right),
\]
where \(f_\chi\) is the conductor of \(\chi^*\). In particular \(D_c\) is meromorphic. Its residue at \(1\) is \(\alpha\) and at \(z_t\) it is \(-\alpha P_c(t)\). The logarithmic derivatives of the deleted Euler factors can have poles on \(\Rea z=0\). These lie to the left of the contour used below and can give isolated poles in the meromorphic correction along \(\Rea s=1\).

Fix \(0<\delta<1/2\). Mellin inversion on \(\Rea z=2\) and a shift to \(\Rea z=\delta\) yield
\[
 \begin{aligned}
 F_c(x)&=U(x)+Z_c(x)+R_c(x),\qquad U(x)=\frac\alpha x,\\
 Z_c(x)&=-\alpha\sum_{t\in\mathcal I}P_c(t)\Gamma(z_t)x^{-z_t}.
 \end{aligned}
\]
To bound the shifted integral \(R_c\) and sum the zero terms, we use the fixed-modulus count of zeros with multiplicity in a unit interval about \(y\). It is \(O_q(\log(|y|+4))\). Under GRH, the zeros with \(|t-y|\le1/2\) lie in the disc of radius \(8/5\) about \(2+\ii y\). Apply Jensen's formula with an outer radius \(7/4\), using \((z-1)\zeta(z)\) for the conductor-one function. The Euler products give a uniform lower bound at the center. Summation by parts with the bounded partial sums of a nonprincipal character gives polynomial growth on the outer disc. For zeta, summation by parts with \(\lfloor x\rfloor-x\) after clearing its pole gives the same type of bound. Jensen's formula then gives the claimed count, with multiplicity, after summing over the characters.

The local logarithmic derivative expansions are \cite[Theorem~9.6(A)]{Tit} for zeta and \cite[Lemma~12.6, (12.5)]{MV} for primitive nonprincipal characters. See also \cite[p.~139, (6)]{Ruppel}. The primitive formula covers the strip \(-1\le\Rea z\le2\). To see why the expansion applies away from zeros at any large height \(y\), subtract the Hadamard logarithmic derivatives of the completed primitive function at \(z\) and \(2+\ii y\). For \(|t-y|>1\), each difference of reciprocals is \(O(|t-y|^{-2})\), and summing by unit windows gives \(O_q(\log(|y|+4))\). The denominator at \(2+\ii y\) is bounded away from zero for every zero term. Thus the local reciprocal terms at that point are also \(O_q(\log(|y|+4))\) in sum. The Euler product bounds the uncompleted logarithmic derivative there, and Stirling's formula bounds the contribution of the completion factors by \(O_q(\log(|y|+4))\). This gives the expansion used on the full vertical contour. Conjugation transfers the positive-height formula to negative heights.

On \(\Rea z=\delta\) the critical zeros are at horizontal distance \(1/2-\delta\), so the classical local logarithmic derivative estimates give \(D_c(\delta+\ii y)=O_{q,\delta}(\log(|y|+4))\). For the horizontal edges choose heights in each \([N,N+1]\) at distance \(\gg_q1/\log(N+4)\) from all ordinates and their reflections. The unit counts bound the excluded length, and the same local estimates give an \(O_{q,\delta}(\log^2(N+4))\) bound on these edges. By Stirling's formula \cite[Section~5.11(i)]{DLMF}, Gamma decays faster than any inverse power of the height on \(\delta\le\Rea z\le2\), so the horizontal integrals tend to zero for each \(x>0\). The integral on \(\Rea z=\delta\) is absolutely convergent and its absolute value is bounded by a constant times \(x^{-\delta}\). The unit count and Gamma decay also give absolute summability of the coefficients in \(Z_c\).

For each \(k\), at most \(k\) pairs have \(m+n=k\) and their von Mangoldt products are at most \(\log^2 k\). For \(\Rea s>2\), the resulting majorant justifies integrating term by term to obtain \(\Gamma(s)\Phi_{a,b;q}(s)=\int_0^\infty F_a(x)F_b(x)x^{s-1}\,dx\). On \((0,1)\) collect the terms containing \(U\) first and write the product as
\[
 U(F_a+F_b)-U^2+Z_a Z_b+Z_aR_b+Z_bR_a+R_aR_b.
\]
Completing the first term to \((0,\infty)\) gives the meromorphic correction
\[
 \mathcal W(s)=\alpha\Gamma(s-1)(D_a(s-1)+D_b(s-1))-\frac{\alpha^2}{s-2}.
\]
This correction contains the imprimitive Euler terms through \(D_a,D_b\). The factor \(\Gamma(s-1)\) and possible trivial zeros of the inducing functions at \(z=0\) also enter the correction at \(s=1\). Write \(\Phi_{a,b;q}^{\mathrm{cont}}\) for the continuation. Then
\[
 \Gamma(s)\Phi_{a,b;q}^{\mathrm{cont}}(s)=\mathcal W(s)+\mathcal H(s)+
 \sum_{t,t'\in\mathcal I}
 \frac{\alpha^2 P_a(t)P_b(t')\Gamma(z_t)\Gamma(z_{t'})}{s-1-\ii(t+t')}.
\]
Here \(\mathcal H\) is holomorphic on \(\Rea s>1/2+\delta\). It consists of \(Z_aR_b+Z_bR_a+R_aR_b\) integrated on \((0,1)\) and the tail of \(F_aF_b-U(F_a+F_b)\) integrated on \((1,\infty)\). For the first integral use \(Z_c=O_q(x^{-1/2})\) and \(R_c=O_{q,\delta}(x^{-\delta})\). For the tail, each \(F_c\) decays exponentially as \(x\to\infty\). Absolute summability of the Gamma-weighted terms justifies termwise Mellin integration and locally uniform convergence of the pair sum on \(\Rea s>1\).

As in the unrestricted case \cite[p.~297]{BRS}, we extract a boundary coefficient by a normal limit. At \(s=1+\ii\tau+\eta\), multiply the corrected function \(\Gamma(s)\Phi_{a,b;q}^{\mathrm{cont}}(s)-\mathcal W(s)\) by \(\eta>0\). The kernel for the pair sum is \(\eta/(\eta+\ii(\tau-t-t'))\). It is bounded by one and tends to the indicator of \(t+t'=\tau\). The term \(\eta\mathcal H(s)\) tends to zero. Dominated convergence as \(\eta\downarrow0\) gives the combined coefficient
\[
 M_{a,b}(\tau)=\alpha^2
 \sum_{\substack{t,t'\in\mathcal I\\t+t'=\tau}}
 P_a(t)P_b(t')\Gamma(z_t)\Gamma(z_{t'}).
\]
We write \(M(\tau)\) for \(M_{1,b}(\tau)\) in the rest of the proof. Since \(\Gamma\) and \(\mathcal W\) are meromorphic, a meromorphic extension of the series would give one of the corrected function. If \(M(\tau)\ne0\), the Laurent expansion of that extension at \(1+\ii\tau\) must have a simple pole to give a finite nonzero normal limit. If such \(\tau\) are dense, every proposed extension disc would contain an accumulation of poles. This reduces the theorem to density of nonzero coefficients.

\section{Two high terms with a common sum}\label{two}
Fix \(Y>0\) and \(0<|\tau|\le Y\). When both ordinates of a pair with sum \(\tau\) are sufficiently large in absolute value, they have opposite signs. The unordered pair is then \(\{-u,u+\tau\}\) for a unique \(u>0\). Put
\[
 G_\tau(u)=\Gamma(1/2+\ii(u+\tau))\,\Gamma(1/2-\ii u),
 \qquad d_u=d(-u,u+\tau).
\]
The Gamma-weighted contribution of this pair to \(M(\tau)\) is \(\alpha^2 d_u G_\tau(u)\).

The phase calculation in \cite[Section~3.5, pp.~16--17]{PhaseCones} uses a digamma expansion to compare Gamma products at different heights. We use Euler's limit formula to bound the relative phase, with strictness for arbitrarily small nonzero \(\tau\).

\begin{lemma}[Relative Gamma phase]\label{phase}
Suppose \(0<|\tau|\le Y\), \(u>0\), \(u\ge2Y\), \(u<v\le2u\), and \(16Y(v-u)/u\le1\). For \(z=G_\tau(v)/G_\tau(u)\),
\[
 0<\frac{|\Ima z|}{|z|}\le16Y\frac{v-u}{u}.
\]
\end{lemma}

\begin{proof}
First take \(\tau>0\). Euler's limit formula \cite[(5.8.1)]{DLMF} gives
\[
 \Gamma(\xi)=\lim_{N\to\infty}
 \frac{N^\xi N!}{\xi(\xi+1)\cdots(\xi+N)}.
\]
In the Gamma product the exponent of \(N\) is \(1+\ii\tau\) at both heights. Thus \(z\) is the limit of the products with factors
\[
 \frac{A_j(u)+\ii Q_j}{A_j(v)+\ii Q_j},\qquad
 c_j=j+\tfrac12,\quad A_j(x)=c_j^2+x(x+\tau),\quad Q_j=c_j\tau
 \quad(j\ge0).
\]
Indeed \((c_j+\ii(x+\tau))(c_j-\ii x)=A_j(x)+\ii Q_j\). Each factor has argument
\[
 \arctan\!\frac{Q_j}{A_j(u)}-\arctan\!\frac{Q_j}{A_j(v)}
 \ \in\
 \left(0,\frac{Q_j(A_j(v)-A_j(u))}{A_j(u)^2}\right].
\]
The first factor alone gives a strictly positive lower bound for the sum of these arguments. For \(A=u(u+\tau)>0\),
\(\sum_{j\ge0} c_j/(c_j^2+A)^2\le2/A\).
For \(j\ge1\) we have the telescoping estimate
\[
 \frac{c_j}{(c_j^2+A)^2}
 \le \frac{1}{j^2+A}-\frac{1}{(j+1)^2+A}.
\]
To see the inequality, write the right side as \(2c_j/((j^2+A)((j+1)^2+A))\). The product in the denominator is
\((X+1/4)^2-c_j^2\), where \(X=c_j^2+A\ge9/4\). Since \(X/2+1/16\le X^2\), the product is at most \(2X^2\). The \(j=0\) term is at most \(1/A\), since \(A/2\le(A+1/4)^2\). Summing gives the asserted bound.

For positive \(\tau\), this bounds the sum of the angles by \(2\tau(v(v+\tau)-u(u+\tau))/(u(u+\tau))\). For \(\tau<0\), use \(G_\tau(x)=\overline{G_{-\tau}(x+\tau)}\). The same bound with \(|\tau|\) in the numerator applies after the shift. For either sign write
\[
 B=2|\tau|\frac{v(v+\tau)-u(u+\tau)}{u(u+\tau)}.
\]
Since \(v(v+\tau)-u(u+\tau)=(v-u)(v+u+\tau)\le4u(v-u)\) and \(u+\tau\ge u/2\), we have \(B\le16Y(v-u)/u\le1\). In the positive-frequency product, the partial sums of the angles increase from the first factor's positive angle to a limit at most \(B\). Gamma has no zeros, so this limit is the argument of the product limit. Conjugation reverses the sign for negative frequency. In both cases \(0<|\arg z|\le B\), and \(0<|\Ima z|/|z|=|\sin(\arg z)|\le |\arg z|\).
\end{proof}

\begin{lemma}[Noncancellation of two pairs]\label{noncan}
For each \(q\) and \(Y>0\) there is \(U_0\ge2Y\) such that if \(U_0<u<v\), both \(\{-u,u+\tau\}\) and \(\{-v,v+\tau\}\) are pairs in \(\mathcal I\), \(d_ud_v\ne0\) and \(0<|\tau|\le Y\), then \(d_uG_\tau(u)+d_vG_\tau(v)\ne0\).
\end{lemma}

\begin{proof}
First we bound how far apart two cancelling pairs could be in height. Then we compare their relative Gamma phase with the separation forced by the cyclotomic coefficients. Work in \(K=\Q(\zeta_h)\) of degree \(d_K\), where \(h=\varphi(q)\). Every character value at a unit is an \(h\)-th root of unity and hence an algebraic integer in \(K\). Every embedding sends these values to roots of unity. Since \(m_\chi(t)\ge0\), each conjugate of \(P_c(t)\) has modulus at most \(P_1(t)\). The local zero count gives a bound
\(H(u)=C_{q,Y}\log^2(u+4)\ge1\) for every conjugate of \(d_u\), with \(C_{q,Y}\) fixed. The field norm of a nonzero algebraic integer is a nonzero rational integer. Therefore
\[
 H(u)^{-(d_K-1)}\le |d_u|\le H(u)\quad(d_u\ne0).
\]
If \(u<v\) are two heights with \(d_uG_\tau(u)+d_vG_\tau(v)=0\), compare the moduli. The identity
\(|\Gamma(1/2+\ii x)|^2=\pi/\cosh(\pi x)\) \cite[(5.4.4)]{DLMF} gives
\[
 \frac{|G_\tau(v)|}{|G_\tau(u)|}\le2e^{-\pi(v-u)}
\]
when \(u,u+\tau\ge0\). Hence \(e^{\pi(v-u)}\le2H(v)H(u)^{d_K-1}\le2H(v)^{d_K}\), using monotonicity of \(H\). If \(v>2u\), the left side grows exponentially in \(v\) while the right side grows at most as a power of \(\log v\). Thus \(v\le2u\) at sufficiently high \(u\). Now \(x\le e^x\) for \(x\ge0\) gives \(v-u=O_{q,Y}((\log u)^{2d_K})\). This bound suffices because any fixed power of \(\log u\) divided by \(u\) tends to zero. In particular the small-angle hypothesis of Lemma~\ref{phase} holds at high \(u\).

Write the assumed cancellation as \(d_u=-d_v z\), \(z=G_\tau(v)/G_\tau(u)\). It follows that
\[
 \frac{|\Ima(d_u\overline{d_v})|}{|d_u d_v|}=\frac{|\Ima z|}{|z|}.
\]
Lemma~\ref{phase} says that this quantity is positive and \(O_{q,Y}((\log u)^{2d_K}/u)\). The algebraic integer \(D=d_u\overline{d_v}-\overline{d_u}d_v\) is therefore nonzero. Every conjugate of \(D\) has modulus at most \(2H(u)H(v)\) by the bounds for the conjugates of \(d_u,d_v\) and their complex conjugates. The field norm then gives
\[
 \frac{|\Ima(d_u\overline{d_v})|}{|d_ud_v|}
 =\frac{|D|}{2|d_ud_v|}
 \ge(2H(u)H(v))^{-d_K}
 \gg_{q,Y}(\log u)^{-4d_K}.
\]
At sufficiently high \(u\) this contradicts the upper bound. The cutoff depends on \(q,Y\), and the strict sign of the phase only requires \(\tau\ne0\).
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{density}
By the boundary criterion in Section~\ref{heat}, it suffices to show that the frequencies \(\tau\) with \(M(\tau)\ne0\) are dense. We prove this by contradiction.
\subsection{From combined coefficients to individual pairs}
Suppose \(M\) vanishes on a bounded open interval. By the hypothesis, it contains an open subinterval on which each nonzero \(\tau\) has at most two contributing unordered pairs with distinct entries. Choose \(Y\) bounding the absolute values of the frequencies in the original interval and take a cutoff \(C>\max\{U_0,2Y\}\) with \(U_0\) from Lemma~\ref{noncan}. If \(|t+t'|\le Y\) and \(|t|\le C\), then \(|t'|\le C+Y\). Local finiteness of \(\mathcal I\) therefore gives only finitely many such sums in the interval. Choose a nonempty open interval \(J=(L,R)\) inside the two-pair subinterval that avoids these finitely many sums and zero. All pairs with sum in \(J\) have opposite-sign ordinates of absolute value greater than \(C\). In particular there are no diagonals. In \(J\), a single contributing pair would give a nonzero combined coefficient since Gamma has no zeros, and two contributing pairs would give one by Lemma~\ref{noncan}. Therefore every individual coefficient with sum in \(J\) vanishes. We now rule out this last possibility using only the vanishing of the individual coefficients at high ordinates.

\subsection{Overlapping windows with a common zeta ordinate}
The positive weight \(P_1(t)\) allows us to form \(r(t)=P_b(t)/P_1(t)\) on \(\mathcal I\). Conjugation of the inducing functions gives \(P_c(-t)=\overline{P_c(t)}\) and hence \(r(-t)=\overline{r(t)}\). If \(u,w\) are high positive ordinates and \(u-w\in J\), we have
\[
 0=d(-w,u)=P_1(w)P_1(u)\bigl(r(u)+\overline{r(w)}\bigr).
\]
If \(u<v\) are high positive ordinates less than \(|J|/4\) apart, the intervals \(u-J\) and \(v-J\) overlap over a length greater than \(3|J|/4\) (Figure~\ref{overlap}). Littlewood's gap theorem implies that every interval of any fixed positive length sufficiently far up the positive axis contains an ordinate of a nontrivial zeta zero \cite[Theorem~9.11]{Tit}. Fixed-modulus GRH puts these zeros on the critical line and their ordinates in \(\mathcal I\). Apply this to obtain a positive zeta ordinate \(w\) in the overlap for sufficiently large \(u,v\). Both \(r(u)\) and \(r(v)\) equal \(-\overline{r(w)}\).

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(240,66)
\put(8,49){\makebox(38,0)[r]{$u-J$}}
\put(56,49){\line(1,0){128}}
\put(56,49){\circle{4}}\put(184,49){\circle{4}}
\put(8,25){\makebox(38,0)[r]{$v-J$}}
\put(81,25){\line(1,0){128}}
\put(81,25){\circle{4}}\put(209,25){\circle{4}}
\put(8,5){\makebox(58,0)[r]{overlap}}
\put(81,5){\line(1,0){103}}
\put(56,59){\makebox(0,0){$u-R$}}
\put(184,59){\makebox(0,0){$u-L$}}
\put(81,15){\makebox(0,0){$v-R$}}
\put(209,15){\makebox(0,0){$v-L$}}
\put(130,37){\circle*{3}}\put(136,37){\makebox(0,0)[l]{$w$}}
\end{picture}
\caption{A common zeta ordinate \(w\) in the two windows puts both \(u-w\) and \(v-w\) in \(J\).}
\label{overlap}
\end{figure}

The same gap estimate puts consecutive sufficiently high members of \(\mathcal I\) less than \(|J|/4\) apart, since \(\mathcal I\) includes the zeta ordinates. Any two ordinates above this threshold have only finitely many members of \(\mathcal I\) between them. Applying the equality along the chain of consecutive ordinates shows that \(r\) is constant on the positive tail. For sufficiently large \(u\), the same gap bound provides a zeta ordinate \(w\in u-J\) on the positive tail. The constant must equal the negative of its conjugate. Therefore \(\Rea P_b(t)=0\) at every sufficiently high positive ordinate and, by conjugation, at the negative tail as well.

\subsection{A prime twist}
For \(q=5\) and \(b=2\), the real weight is the zeta multiplicity minus the quadratic \(L\)-function multiplicity. The complex characters have purely imaginary values at \(2\). The Landau formula with the twist \(2^{\ii t}\) gives opposite main terms for the zeta and quadratic functions, whose character values at \(2\) are \(1\) and \(-1\). The difference is \(-2T\log 2/(\pi\sqrt{2})\) up to logarithmic error. Banks \cite[Section~4]{Banks} uses a distinguishing prime in Landau's formula to compare zeros of two Dirichlet \(L\)-functions.

For the general contradiction to \(\Rea P_b(t)=0\) on the two tails, choose a prime \(p\equiv b\pmod q\) by Dirichlet's theorem \cite[Corollary~4.10]{MV}. The choice ensures \(\chi(p)=\chi(b)\) for every character modulo \(q\). Under fixed-modulus GRH the two-sided fixed-prime Landau formula gives
\[
 \sum_{|t|\le T}m_\chi(t)p^{\ii t}
 =-\frac{T\log p}{\pi\sqrt p}\chi(p)+O_{q,p}(\log T).
\]
For the nonprincipal functions, \cite[Proposition 2]{BHMS} sums \(x^\rho\) over nontrivial zeros with \(|\Ima\rho|\le T\), with multiplicity, for real \(x,T>1\). At a fixed prime \(x=p\) its main term is \(-T\chi^*(p)\log p/\pi\). Its three errors are respectively \(O_{q,p}(\log T)\), \(O_p(1)\), and \(O_{q,p}(\log T)\). The middle error is bounded because the distance to the nearest other prime power is positive. Under fixed-modulus GRH, \(p^\rho=\sqrt p\,p^{\ii\Ima\rho}\). A zero at ordinate zero is counted with its multiplicity and contributes a constant independent of \(T\). For the conductor-one function use the ordinary fixed-prime Landau formula \cite[(1)]{Gonek} and conjugate symmetry to combine the positive and negative ordinates. Since \(p\nmid q\), inducing and induced characters agree at \(p\). Multiply by \(\Rea\overline{\chi(b)}\) and sum over the characters. Orthogonality gives
\[
 \sum_\chi \Rea\overline{\chi(b)}\,\chi(p)
 =\frac12\sum_\chi(1+\chi(b^2))
 =\frac{h}{2}\bigl(1+\mathbf 1_{b^2=1\ (q)}\bigr)>0 .
\]
Consequently
\[
 \sum_{|t|\le T}\Rea P_b(t)p^{\ii t}
 =-\frac{hT\log p}{2\pi\sqrt p}
   \bigl(1+\mathbf 1_{b^2=1\ (q)}\bigr)+O_{q,p}(\log T).
\]
The linear term is nonzero. If the real weights vanished on both tails this sum would be eventually constant. This contradiction shows that every nonempty open interval contains a frequency \(\tau\) for which \(M(\tau)\ne0\).

\paragraph{Conclusion.}
Section~\ref{heat} shows that each of these frequencies would force a simple pole at \(1+\ii\tau\) in the corrected function if a meromorphic extension existed there. Any extension disc centered on the line would therefore contain an accumulation of poles. This proves Theorem~\ref{main}.\qed

\section{Formalization and scope}
From the premises below, Lean proves agreement with the original series, meromorphic continuation to \(\Rea s>1\), and the natural boundary in Theorem~\ref{main}. The main declaration is
\begin{center}
\texttt{mixedGoldbach\_natural\_boundary}.
\end{center}
Lean checks the exponential sum formula, Mellin continuation, normal-limit identity, phase estimate from Euler's limit formula, cyclotomic coefficient bounds, and density of nonzero coefficients. The specialization for classes \(1,2\) modulo \(5\) is \texttt{one\_two\_mod\_five\_Goldbach\_boundary}.

For a supplied prime \(p\equiv b\pmod q\), the general declaration takes four analytic premises in addition to fixed-modulus GRH and the local two-pair condition. The modulo-five declaration fixes \(p=2\).
\begin{itemize}
\item \texttt{Z3} gives the local expansion of \(\zeta'/\zeta\) by the zeros within one unit of the height, with logarithmic error \cite[Theorem~9.6(A)]{Tit}. Including zeros at distance exactly one changes the sum by at most the same order.
\item \texttt{LogDerivPrimitiveLocal} is the corresponding expansion for the inducing primitive nonprincipal functions \cite[Lemma~12.6, (12.5)]{MV} and \cite[p.~139, (6)]{Ruppel}.
\item \texttt{ZLittlewood} supplies a zeta ordinate within \(O(1/\log\log\log t)\) of each sufficiently large \(t\) \cite[Section~2.1]{Lit}. Section~\ref{density} uses only that the gap bound tends to zero.
\item \texttt{ClassPrimeLandau} is the normalized limit of the prime moment with weights \(\Rea P_b(t)\). Section~\ref{density} derives this limit by summing the primitive Landau formulas and using character orthogonality. The limit is a premise of the Lean theorem.
\end{itemize}
The GRH predicate ranges over every inducing function, including zeta. The local bound quantifies over nonempty open subintervals as in Theorem~\ref{main}, and the boundary predicate rules out meromorphic agreement on the right side of any disc centered on the line.

The Lean development is available under the Apache 2.0 license in
\href{https://github.com/lpkralv/mixed-goldbach-natural-boundary/releases/tag/v1.0}{release \texttt{v1.0}} at
\begin{center}
\url{https://github.com/lpkralv/mixed-goldbach-natural-boundary}.
\end{center}
The \href{https://github.com/lpkralv/mixed-goldbach-natural-boundary/tree/3061e8f5a18adcbc2d8474210dd5943d6e6c5912}{README at the release commit} maps the results to their Lean declarations.
Both boundary declarations are in the module
\begin{center}
\texttt{GoldbachBoundaries.ResidueClass.MixedBoundary}.
\end{center}
The release pins Lean 4.34.0, Mathlib and the other dependencies. From the repository root run
\begin{center}
\texttt{lake build GoldbachBoundaries.ResidueClass.MixedBoundary}
\end{center}
Then run \texttt{lake env lean Audit.lean} to print both boundary theorem signatures and the axiom lists for all eight declarations in the README. Each list contains only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\bigskip
\begin{samepage}
\noindent\textbf{Author and AI contributions.}
Louis P. Slothouber initiated the mixed-class investigation, chose the research direction, and specified the independent review and Lean verification requirements. AI agents derived most of the proof, wrote the Lean development and manuscript draft, and ran the technical reviews.
\par\end{samepage}


\begin{thebibliography}{99}
\bibitem{Banks}
W. D. Banks, Comparing zeros of distinct Dirichlet \(L\)-functions,
\emph{Publ. Math. Debrecen} 106 (2025), 327--335.
\href{https://doi.org/10.5486/PMD.2025.9899}{doi:10.5486/PMD.2025.9899}.
\bibitem{BHMS}
G. Bhowmik, K. Halupczok, K. Matsumoto and Y. Suzuki,
Goldbach representations in arithmetic progressions and zeros of Dirichlet \(L\)-functions,
\emph{Mathematika} 65 (2019), 57--97.
\href{https://doi.org/10.1112/s0025579318000323}{doi:10.1112/s0025579318000323}.
\bibitem{BRS}
G. Bhowmik, O. Ramar\'e and J.-C. Schlage-Puchta,
Tauberian oscillation theorems and the distribution of Goldbach numbers,
\emph{J. Th\'eor. Nombres Bordeaux} 28 (2016), 291--299.
\href{https://doi.org/10.5802/jtnb.940}{doi:10.5802/jtnb.940}.
\bibitem{BSP}
G. Bhowmik and J.-C. Schlage-Puchta, Meromorphic continuation of the Goldbach generating function,
\emph{Funct. Approx. Comment. Math.} 45 (2011), 43--53.
\href{https://arxiv.org/abs/1002.4806}{arXiv:1002.4806}.
\bibitem{CGZ}
M. Cantarini, A. Gambini and A. Zaccagnini,
Ces\`aro averages for Goldbach representations with summands in arithmetic progressions,
\emph{Int. J. Number Theory} 17 (2021), 2379--2393.
\href{https://doi.org/10.1142/S1793042121500937}{doi:10.1142/S1793042121500937}.
\bibitem{EgamiMatsumoto}
S. Egami and K. Matsumoto, Convolutions of the von Mangoldt function and related Dirichlet series,
in \emph{Number Theory: Sailing on the Sea of Number Theory}, World Scientific, 2007, pp.~1--23.
\bibitem{Gonek}
S. M. Gonek, A formula of Landau and mean values of \(\zeta(s)\),
in \emph{Topics in Analytic Number Theory}, University of Texas Press, 1985, pp.~92--97.
\bibitem{Lit}
J. E. Littlewood, Two notes on the Riemann zeta-function,
\emph{Proc. Cambridge Philos. Soc.} 22 (1924), 234--242.
\bibitem{MV}
H. L. Montgomery and R. C. Vaughan,
\emph{Multiplicative Number Theory I: Classical Theory},
Cambridge University Press, 2007.
\bibitem{Ruppel}
F. R\"uppel, Convolutions of the von Mangoldt function over residue classes,
\emph{\v{S}iauliai Math. Semin.} 7(15) (2012), 135--156.
\bibitem{ClassOne}
L. P. Slothouber, Natural boundaries and real-point limits for class-one Goldbach series.
Version 3 (2026). \href{https://doi.org/10.5281/zenodo.24613364}{doi:10.5281/zenodo.24613364}.
\bibitem{PhaseCones}
L. P. Slothouber, Phase cones for Gamma-weighted atoms of additive Dirichlet series.
Version 1 (2026). \href{https://doi.org/10.5281/zenodo.24550714}{doi:10.5281/zenodo.24550714}.
\bibitem{Tit}
E. C. Titchmarsh, \emph{The Theory of the Riemann Zeta-function},
second ed., revised by D. R. Heath-Brown, Oxford University Press, 1986.
\bibitem{DLMF}
NIST Digital Library of Mathematical Functions,
Chapter 5, \href{https://dlmf.nist.gov/5}{Gamma Function}.
\end{thebibliography}
\end{document}